\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[unicode,hidelinks,
  pdftitle={Testing Polynomial Irreducibility over the Rationals in Almost Linear Time},
  pdfauthor={Yang Zhou and Mingsheng Wang},
  pdfsubject={Randomized algorithms for dense univariate polynomials},
  pdfkeywords={irreducibility testing, rational polynomials, randomized algorithms, bit complexity, root counts modulo primes, Galois orbits, Weil heights, prime ideal theorem}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Qa}{\Q^{\mathrm{ab}}}
\newcommand{\E}{\mathbb E}
\newcommand{\soft}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\newcommand{\hw}{\mathrm h}
\newcommand{\Om}{\Omega}
\newcommand{\B}{\mathcal B}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Li}{Li}

\title{Testing Polynomial Irreducibility over the Rationals\\in Almost Linear Time}
\author{Yang Zhou\qquad Mingsheng Wang\\[3pt]
  \small Institute of Information Engineering, Chinese Academy of Sciences, Beijing, China}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We test irreducibility over $\mathbb{Q}$ in $(dH)^{1+o(1)}$ bit
operations for a dense integer polynomial of degree $d$ with
at most $H$ bits per coefficient. For each fixed $A>0$, the
two-sided error is at most $d^{-A}$ on every input. Weinberger
proposed counting distinct irreducible factors by averaging root counts
modulo primes. After testing for zero roots, repeated factors
and cyclotomic factors, we cap each count. We prove that the
capped means still separate irreducible from reducible inputs
by a constant. The proof combines Galois orbits of root pairs
with height bounds due to Amoroso and Zannier and to
Amoroso and Viada. This gives
$\widetilde{O}_{A,\varepsilon}(dH^{1+\varepsilon})$ bit operations
for every fixed $\varepsilon>0$. A separate height estimate in
the appendix reduces the sample size.
\end{abstract}

\section{Introduction}\label{sec:intro}

Can we test a univariate integer polynomial for irreducibility
over $\Q$ in almost the time it takes to read its coefficients?
We give a randomized algorithm that does so for every dense input.

Weinberger~\cite{Weinberger} proposed using modular root counts
to count irreducible factors. For a fixed squarefree polynomial,
the mean number of roots modulo a uniform prime in $[x,2x)$ tends
to its number of irreducible factors over $\Q$ as $x\to\infty$.
See Breuillard and Varj\'u~\cite[Theorem~8 and the ensuing discussion]{BV}.

How many primes must we sample? For $d$ a power of two, the
irreducible polynomial $X^d+1$ has $d$ roots at primes
$p\equiv1\pmod{2d}$ and none at other odd primes. A fraction
$1/d$ of the primes accounts for the entire limiting mean.
We handle cyclotomic factors separately and show that for the
remaining factors we can safely cap the contribution of each prime.
\subsection{Results}

For $f\in\Z[X]$ of degree $d\ge2$, let
$H=\lceil\log_2(1+\norm f_\infty)\rceil$, where $\norm f_\infty$
is the largest absolute coefficient. The dense list uses $H$ bits
and a sign per coefficient. We count bit operations including
random bits. The notation $\soft$ hides powers of $\log(2d+2H)$.
Unsubscripted logarithms are natural.
\begin{theorem}\label{th:main}
For each fixed $A>0$ there is a randomized algorithm that decides
whether $f$ is irreducible over $\Q$ with two-sided error at most
$d^{-A}$ on every input. Its worst-case bit complexity satisfies both
\[
     \soft_{A,\eps}(dH^{1+\eps})\quad\text{for every fixed }\eps>0
     \qquad\text{and}\qquad \soft_A(dH+d^2).
\]
The same algorithm works for all $\eps$. In particular, its bit
complexity is $(dH)^{1+o(1)}$ as $dH\to\infty$.
\end{theorem}

For bounded $H$ the first bound is quasilinear in $d$.
For $H\ge d$ the second is quasilinear in the input size.
The proof in Sections~\ref{sec:test}--\ref{sec:classes} uses published
height estimates. Appendix~\ref{sec:strong} reduces the number of
primes in the intermediate range and gives the bound
\[
    \soft_A\!\left(dH\exp\!\left(O\!\left(
                \sqrt{\log(2H)\log\log(6d)}\right)\right)\right).
\]
This refinement uses a bound on a product of heights proved in
Appendices~\ref{sec:product}--\ref{sec:isolate}.

\subsection{Related work}

\paragraph{Factorization.}
A.~K. Lenstra, H.~W. Lenstra, Jr., and Lov\'asz~\cite[Theorem~3.6]{LLL}
gave a deterministic polynomial-time algorithm for factoring over
$\Q$. Ye and Zhang~\cite[Corollary~1]{YZ} recover all factors and
multiplicities by two random projections in expected
$\soft(d^{13/4+o(1)}+d^{1+o(1)}H)$ bit operations. They use a
Las Vegas algorithm for dense inputs, with $H$ differing from ours
by at most one bit. Our decision algorithm allows bounded error.

\paragraph{Degrees of modular factors.}
A rational factor degree must be a subset sum of factor degrees
modulo every degree-preserving prime. Musser~\cite{Musser} studied
the average efficiency of this test. Abbott~\cite[Section~2.1]{Abbott}
describes its certificates and inputs where every good prime
leaves a common proper degree. Pemantle, Peres, and
Rivin~\cite[Section~1 and Theorem~1.5]{PPR} study the analogous
cycle lengths of independent uniform permutations.
Rivin~\cite[Section~2]{Rivin} discusses the test for generic inputs.
Our analysis uses only the number of linear factors at each good
prime and applies to every input.

\paragraph{Averaging root counts.}
In their work on random polynomials, Breuillard and
Varj\'u~\cite[Sections~3--4]{BV} express moments of root counts
using Galois orbits of tuples. We use this correspondence to
identify which pair orbits can contribute to the loss from capping.
Cao, Gao, Huang, and Nie~\cite[Theorem~10 and Corollary~15]{Sparse}
place irreducibility of sparse integer polynomials in $\mathsf{PP}$
by comparing a weighted root average with $3/2$. Their weights
detect repeated factors. We use the same threshold and prime ideal
estimates. Our goal is bounded error with few prime samples.

\subsection{Why a cap works}

After preliminary tests we may assume $f$ is squarefree with
$f(0)\ne0$ and no cyclotomic factor. At a random prime where
$f$ retains its degree and is squarefree, write $X_f$ and $X_g$
for the root counts of $f$ and an irreducible factor $g$.
We call such primes good and put all counts equal to zero
elsewhere. For a suitable $R$ we prove uniformly in $g$ that
\[
              \E X_g=1+o(1)
              \qquad\text{and}\qquad
              \E\min(X_g,R)\ge 0.9 .
\]

The algorithm observes only $X_f$. If $f$ has two distinct factors
$g_1,g_2$, their roots are disjoint at each good prime, so
\begin{equation}\label{eq:gap}
      \min(X_f,2R)\ \ge\
             \min(X_{g_1},R)+\min(X_{g_2},R).
\end{equation}
The mean on the left is then at least $1.8$. On an irreducible
input it is at most $1+o(1)$. No independence between factors is
needed. For instance, the two factors of $(X^3-2)(2X^3-1)$ have
identical counts at good primes because inversion pairs their roots.

The second moment is at most $2R$ times the mean, so $O(R)$
samples suffice for constant error. After batch reduction,
each count costs $\soft(d)$ bit operations. We show that
$R=\soft_\eps(H^{1+\eps})$ suffices for every fixed
$\eps>0$.

To see where $R$ comes from, suppose a prime fixes many roots of
$g$ under Frobenius. It also fixes many ordered pairs of roots.
In the orbit of $(\alpha,\beta)$, fixing $\alpha$ leaves
$[\Q(\alpha,\beta):\Q(\alpha)]$ choices for the second root.
There are few orbits with many choices, and each orbit contributes
about one fixed pair on average. The other orbits involve conjugates
of small relative degree. The height of a root of $g$ is at most
$O((H+\log d)/\deg g)$. Height lower bounds then force the small-degree
conjugates to have low multiplicative rank. We bound how many classes
modulo roots of unity can have this rank and how many fixed roots
one class can contribute. Together these estimates bound the mean
discarded by the cap.

\section{The irreducibility test}\label{sec:test}

Sample primes independently and uniformly in $[x,2x)$, where
$M=2d+2H$ and $x=2^{\lceil\log_2 M\rceil^2}$. Each prime has
polylogarithmic bit length, yet $x$ eventually exceeds every
fixed power of $M$. A prime $p$ is good if $f\bmod p$ has degree
$d$ and is squarefree. At such a prime,
\[
              X_f(p)=\deg\gcd(f\bmod p,X^p-X).
\]
We reduce $X^p$ modulo the image of $f$ before computing the gcd.
At bad primes $X_f$ and the counts $X_g$ of all primitive
irreducible factors are zero.

\subsection{The sample size}

Write $L=\lceil\log_2(4d)\rceil$ and $P=H+L$. Choose a sufficiently
large absolute integer $C$ and set
\begin{equation}\label{eq:R}
   R=\min\left\{d,\ \min_{1\le k\le L}
                P\,\lceil P^{1/k}\rceil L^{Ck^3}\right\}.
\end{equation}
The parameter $k$ ranges over integers. It will bound the
multiplicative rank in Section~\ref{sec:classes}. A larger $k$
reduces the power of $P$ at the cost of a larger power of $L$.

\begin{lemma}[Mean after capping]\label{le:target}
Suppose $f$ is squarefree, $f(0)\ne0$, and $f$ has no cyclotomic
factor. For each irreducible factor $g$ of $f$,
\[
     \E X_g=1+o(1),\qquad \E\min(X_g,R)\ge 0.9
\]
uniformly for sufficiently large $M$.
\end{lemma}

\paragraph{One trial.}
Run the preliminary tests of Section~\ref{sec:screen}. If they
return a decision, use it. Otherwise sample $512R$ fresh primes
$p_i$ and return \emph{irreducible} precisely when
\begin{equation}\label{eq:rule}
            \frac{1}{512R}\sum_{i=1}^{512R}\min(X_f(p_i),2R)
                  <\frac32 .
\end{equation}

For inputs satisfying Lemma~\ref{le:target}, put $Z=\min(X_f,2R)$
and $\mu=\E Z$. Then $\mu\le1.1$ in the irreducible case and
$\mu\ge1.8$ in the reducible case by~\eqref{eq:gap}.
Since $\Var Z\le\E Z^2\le 2R\mu$, Chebyshev's inequality bounds
the probability of a wrong decision in~\eqref{eq:rule} by
\[
               \frac{\mu}{256(\mu-3/2)^2}\le\frac5{64}.
\]
The fresh samples are independent of the preliminary tests.

\subsection{Zero, repeated, and cyclotomic roots}\label{sec:screen}

These tests leave only inputs covered by Lemma~\ref{le:target},
proved in Sections~\ref{sec:pairs} and~\ref{sec:classes}.
The probability of an incorrect early decision is $o(1)$.

\paragraph{Zero and repeated roots.}
If $f(0)=0$, return \emph{reducible}. Sample one prime $p$.
If it is bad, return \emph{reducible}. A repeated factor over
$\Q$ always causes a bad reduction. For squarefree $f$, every
bad prime divides the nonzero integer $\lc(f)\disc(f)$, of
polynomial bit length in $M$ by Hadamard's inequality. Hence
the probability of a bad prime is $o(1)$.

\paragraph{Testing for a cyclotomic factor.}
Bradford and Davenport~\cite{BD} use powers of roots to recognize
cyclotomic polynomials. Beukers and Smyth~\cite[Section~2]{BS}
use gcds with power substitutions to extract the cyclotomic part.
Here a potential cyclotomic factor triggers a test of whether
$f$ itself is a scalar multiple of a cyclotomic polynomial.

If $\Phi_n$ divides $f$, then $\varphi(n)\le d$ and $n\le J=2dL$.
Indeed $\varphi(n)\ge\sqrt{n/2}$ by the prime power formula, and
$n/\varphi(n)\le 1+\log_2 n$ by ordering the distinct prime
divisors and bounding the $i$th one below by $i+1$.
At the same good prime $p$, test whether
\[
      \gcd\big(f(X),f(X^\ell)\big)\quad\text{in }\F_p[X]
\]
has positive degree for any of the first $2L+1$ primes $\ell$.
If all gcds are constant, proceed to~\eqref{eq:rule}.
Indeed some such $\ell$ is coprime to $n$, so that the $\ell$th
power permutes the primitive $n$th roots and $\Phi_n$ would divide
both arguments.

If $f$ is irreducible and noncyclotomic, none of these gcds
is nonconstant in characteristic zero. Otherwise a nonzero
root $\alpha$ would be conjugate to $\alpha^\ell$. Iteration of
a Galois automorphism would give $\alpha=\alpha^{\ell^j}$ for
some $j>0$. The corresponding nonzero resultants have polynomial
bit length in $M$. The probability that any gcd is nonconstant
modulo $p$ is therefore $o(1)$.

\paragraph{Recognizing a single cyclotomic polynomial.}
If some gcd has positive degree, choose a uniform $z\in\F_p$.
Return \emph{reducible} if $z^j=1$ for some $1\le j\le J$.
Otherwise compute $\Phi_n(z)$ for $1\le n\le J$ in increasing
order using $z^n-1=\prod_{j\mid n}\Phi_j(z)$. Return
\emph{irreducible} precisely when
$f(z)=\lc(f)\Phi_n(z)$ for some $n$ with $\varphi(n)=d$.

For each candidate with $f\ne\lc(f)\Phi_n$, a nonzero coefficient
of the difference has $O(H+d)$ bits since $\norm{\Phi_n}_1\le 2^d$.
The chance that any such difference vanishes identically modulo $p$
is $o(1)$ by a union bound over candidates, taken before testing
the gcds. The remaining evaluation errors have probability at
most $(J^2+Jd)/p$. This proves the claimed guarantee.

\subsection{Bit complexity and amplification}

\begin{proof}[Proof of Theorem~\ref{th:main} assuming Lemma~\ref{le:target}]
Sample primes by drawing uniform integers in $[x,2x)$ and testing
primality by Agrawal, Kayal, and Saxena~\cite{AKS}.
Allow at most $\lceil C'\log x\log M\rceil$ attempts per request.
On any timeout return an arbitrary answer for that trial. By the
prime number theorem, a sufficiently large absolute $C'$ makes
the total timeout probability $o(1)$ for $O(d)$ requests.
Use rejection from a power-of-two range with an analogous limit
for a uniform residue. Conditional on success, each draw has the
required uniform distribution. The trial error is below $1/4$
for all sufficiently large $M$. The bounded initial range can be
handled by exact factorization~\cite{LLL}. Take the majority of
an odd number of independent trials of order $O_A(\log(2d))$.
A Chernoff bound gives error at most $d^{-A}$.

Compute~\eqref{eq:R} in polylogarithmic time by binary search
for integer roots and by stopping products at $d$.
Prime generation costs $\soft(R)$ per trial. Product and remainder
trees reduce each coefficient at all the sampled primes together,
at a total cost of $\soft(d(H+R))$. Over each $\F_p$ the bit cost
of binary powering, fast polynomial division and gcds is $\soft(d)$
since $\log p=O(\log^2 M)$. For this arithmetic and the work
of Moenck and Borodin on remainder trees, see
Bernstein~\cite[Sections~12, 17--18 and 22]{Fast}.
The preliminary gcds, totient sieve and cyclotomic evaluations
add $\soft(d)$ since $\ell=\log^{O(1)}(2d)$ and
$\sum_{j\le J}\lfloor J/j\rfloor=O(J\log J)$.

The total cost is therefore
\begin{equation}\label{eq:cost}
                         \soft_A(dH+dR).
\end{equation}
Use $R\le d$ for the second bound. For the first, take any fixed
$k\ge1/\eps$ in~\eqref{eq:R} and use $P\le 2HL$. If $k>L$,
the degree is bounded in terms of $\eps$ and $R\le d$ suffices.
Since the algorithm minimizes over $k$, it needs no $\eps$
as input. Absorbing polylogarithms into arbitrarily small positive
powers of $dH$ proves the almost-linear bound.
\end{proof}

\section{Bounding the loss from capping}\label{sec:pairs}

Fix a factor $g$ of degree $s$ as in Lemma~\ref{le:target}.
Let $G$ be the Galois group of its splitting field over $\Q$.
Write $\Om$ for the roots of $g$, fix $\alpha\in\Om$, and put $F=\Q(\alpha)$.
These objects enter only the analysis.

\subsection{Prime averages}\label{sec:averages}

At a good prime the roots of $f$ are integral locally and have
distinct reductions. Inertia fixes every root, and the fixed
points of Frobenius on $\Om$ are precisely the roots counted by
$X_g$. For an orbit $O\subseteq\Om^2$ write $X_O$ for the number
of fixed ordered pairs in $O$, again setting it to zero at bad
primes. These counts are independent of the choice of Frobenius
in its conjugacy class. For a primitive $n$th root of unity
$\zeta_n$ we will use
\begin{equation}\label{eq:prime}
 \E X_g=1+o(1),\qquad \E X_O\le2,\qquad
 \E\big(X_g\mathbf 1_{p\equiv1\bmod n}\big)\le
          \frac{2}{[F(\zeta_n):F]}
          \quad(1\le n\le4d^8).
\end{equation}

To see this, take $K=F$ or $K=\Q(\alpha',\beta')$ for a pair
$(\alpha',\beta')\in O$. The embeddings of $K$ correspond to
the points of the respective orbit. Those fixed by Frobenius
count the degree-one primes of $K$ over $p$. This is the
orbit calculation used by Breuillard and Varj\'u~\cite[Proposition~16
and Lemmas~17--18]{BV}. For the last inequality take
$K=F(\zeta_n)$. If $p\equiv1\pmod n$, then all $n$th roots
of unity are in $\Q_p$. Each degree-one prime of $F$ over $p$
therefore gives $[K:F]$ degree-one primes of $K$.

For clarity, we give the uniform estimate needed to average these
identities. As in Cao, Gao, Huang, and Nie~\cite[Section~3.1]{Sparse},
combine the zero-free half-plane $\Re z>31/32$ of Cureton and
Thorner~\cite[Theorem~1.1]{CT} with the estimate of Frei, Sofos,
and Widmer~\cite[Theorem~1.1 and Section~2]{FSW}, who adapt the
Chebotarev argument of Lagarias and Odlyzko. For the identity
extension $K/K$ and $\delta=1/32$, the count of prime ideals of
norm at most $v>2$ satisfies
\[
     \pi_K(v)=\Li(v)+
       O\big(v^{31/32}(\log|\Delta_K|+[K:\Q]\log(2v))\big).
\]
Here $\Delta_K$ is the discriminant of $K$. This argument only
needs a fixed positive gap from the line $\Re z=1$. For the
stronger result on zeros of Dedekind zeta functions see Alp\"oge,
Anonymous, and Claude~\cite{AAC} and OpenAI~\cite[Theorem~1.1]{ERH}.

All the relevant fields have degree $m\le4d^9$ and
$\log|\Delta_K|$ polynomial in $M$. Indeed, multiply each generating
root of $f$ by $\lc(f)$ to make it integral. The resulting generators
and any $\zeta_n$ have conjugates of log absolute value bounded
above by $O(H+1)$. For two generators $\gamma,\eta$, some integer
$0\le j\le m^2$ makes $\gamma+j\eta$ primitive, since each pair
of different embeddings forbids at most one $j$. The discriminant
of this generator, a product of squared differences, gives the
claimed bound. Subtract the prime ideal estimates at $2x$ and
$x$. At most $O(m\sqrt x)$ ideals have residue degree greater
than one, and bad rational primes account for only polynomially
many ideals. Divide by the number of rational primes in $[x,2x)$.
Since $x=2^{\lceil\log_2 M\rceil^2}$, the normalized error
is smaller than any fixed inverse power of $M$. This proves
\eqref{eq:prime}.

\subsection{Which pairs account for the loss?}\label{sec:loss}

Two roots are in the same \emph{class} if their ratio is a root
of unity. Let $[\beta]$ denote the class of $\beta$. Put
\[
  N=\operatorname{lcm}\{\ord(\beta/\gamma):
                        [\beta]=[\gamma],\ \beta,\gamma\in\Om\},
  \qquad D_p=\gcd(p-1,N).
\]
We will prove $N\le 4s^8$. In particular $p>N$ for large $M$.
The ratio of two fixed roots in the same class is fixed by the
$p$th power map on the $N$th roots of unity. A single class
therefore contributes at most $D_p$ fixed roots.

Let $\Qa$ be the maximal abelian extension of $\Q$ and set
$a=[F\cap\Qa:\Q]$. We need just two estimates, with the same
absolute constant $c$,
\begin{align}
       \E\big(X_g\mathbf 1_{D_p>aL^c}\big)&\le 1/32,
                                                    \label{eq:tail}\\
       aL^c\,\big|\{[\beta]:\beta\in\Om,\
                   [F(\beta):F]\le64s/R\}\big|&\le R
                              \qquad(R<d).           \label{eq:class}
\end{align}
The first weights a prime by the number of roots we could lose
there. The second bounds the number of relevant classes for one
fixed first root. Lemma~\ref{le:tail} proves~\eqref{eq:tail} and
Section~\ref{sec:classes} proves~\eqref{eq:class}.

\begin{proof}[Proof of Lemma~\ref{le:target} from
                 \eqref{eq:prime}--\eqref{eq:class}]
For $R=d$ the cap discards nothing. Otherwise call an orbit of
ordered pairs \emph{large} if it has more than $64s/R$ partners
for a specified first root. For an orbit containing $(\alpha,\beta)$
these partners form the orbit of $\beta$ under the stabilizer of
$\alpha$, of size $[F(\beta):F]$. Transitivity makes the size
independent of the first root. The partner sets partition $\Om$,
so there are at most $R/64$ large orbits. By~\eqref{eq:prime}
the number $B_p$ of fixed pairs in them satisfies $\E B_p\le R/32$.

On $D_p\le aL^c$, each fixed root has at most $R$ fixed partners
in all the other orbits together, by~\eqref{eq:class}. Writing
$u_+=\max(u,0)$, we obtain
\[
       B_p\ge X_g(X_g-R)_+\ge R(X_g-R)_+ .
\]
The expected loss on these primes is at most $\E B_p/R\le1/32$.
On the remaining primes even the full mean contribution is at
most $1/32$ by~\eqref{eq:tail}. Hence
$\E\min(X_g,R)\ge 1+o(1)-1/16\ge0.9$ for large $M$.
\end{proof}

\subsection{The contribution of one class}\label{sec:torsion}

\begin{lemma}\label{le:tail}
We have $N\le4s^8$, and~\eqref{eq:tail} holds for some absolute $c$.
\end{lemma}

\begin{proof}
By transitivity the ratios within any one class have exponent $N$.
Write its roots as $\beta_0\zeta_N^j$, including $j=0$.
For each prime $\ell\mid N$ at least two residues of $j$ modulo
$\ell$ occur. The setwise stabilizer of the class acts transitively
on it by affine transformations of the exponents. It permutes the
occupied residues, so each occurs equally often. A uniform ratio
to $\beta_0$ thus has order divisible by the full $\ell$-part of
$N$ with probability at least $1/2$. The expected logarithm of
its order is at least $\frac12\log N$. Some ratio has order
$n\ge\sqrt N$. Since it belongs to a field generated by two roots,
$\varphi(n)\le s^2$. Now $\varphi(n)\ge\sqrt{n/2}$ gives $N\le4s^8$.

If $N=1$ the tail is empty. Otherwise put $w=\max(4096,L)$ and
$\theta=1/\log w$. We will estimate a fractional moment of $D_p$.
For every positive integer $t$ the identity
\[
         t^\theta=\sum_{n\mid t} n^\theta
                          \prod_{\ell\mid n}(1-\ell^{-\theta})
\]
follows by telescoping at prime powers. The product is over
primes. Let $u$ be uniform in
$U=\Gal(F(\zeta_N)/F)\le(\Z/N\Z)^\times$. For $n\mid N$ the
probability of $u\equiv1\pmod n$ is $1/[F(\zeta_n):F]$.
Using positivity and~\eqref{eq:prime} term by term gives
\begin{equation}\label{eq:moment}
         \E(X_gD_p^\theta)\le2\E_U\gcd(u-1,N)^\theta .
\end{equation}
The index $b$ of $U$ is $[F\cap\Q(\zeta_N):\Q]\le a$.
We show that the right side is $O(b^\theta)$, allowing arbitrary
dependence between the prime power coordinates of $u$.

Reveal the coordinates successively. Conditional on the preceding
ones, the coordinate modulo $\ell^{e_0}\parallel N$ is uniform
on a coset of a subgroup of index $b_\ell=c_\ell\ell^v$, where
$c_\ell\mid\ell-1$ and $0\le v<e_0$. This subgroup is the image
of the kernel fixing the earlier coordinates. Counting fibers
gives $\prod_{\ell\mid N} b_\ell=b$. For
$V=\min(e_0,v_\ell(u-1))$ and $1\le j\le e_0$,
\[
   \Pr(V\ge j\mid\text{past})\le
       \frac{c_\ell}{\ell-1}\min(1,\ell^{1+v-j}).
\]
Indeed reduction modulo $\ell$ has kernel of $\ell$-power order,
giving the first bound. The other follows by counting all units
congruent to one modulo $\ell^j$.

Thus $V$ is dominated by a variable equal to $1+v+Y$ with
probability $c_\ell/(\ell-1)$ and zero otherwise, where
$\Pr(Y\ge i)=\ell^{-i}$ for $i\ge0$. Put
$A_\ell=\E\ell^{\theta Y}=(\ell-1)/(\ell-\ell^\theta)$.
After dividing by $b_\ell^\theta$ we have
\[
 \E\big((\ell^V/b_\ell)^\theta\mid\text{past}\big)
 \le c_\ell^{-\theta}
       \left(1+\frac{c_\ell}{\ell-1}(\ell^\theta A_\ell-1)\right)
 \le \exp\!\left(O\!\left(\frac{\ell^\theta-1}{\ell}\right)\right).
\]
For the last inequality, the middle expression is convex in
$\log c_\ell$. At $c_\ell=1$ its excess over one equals
$\ell(\ell^\theta-1)/((\ell-1)(\ell-\ell^\theta))$. At
$c_\ell=\ell-1$ its value is $(\ell/(\ell-1))^\theta A_\ell$.
Both endpoints give the bound since $\theta\le1/8$.

Multiply the conditional estimates. For $\ell\le w$ use
$\ell^\theta-1\le e\theta\log\ell$ and
$\sum_{\ell\le w}(\log\ell)/\ell=O(\log w)$ by counting
the prime factors of $w!$. For $\ell>w$ use
$(\ell^\theta-1)/\ell\le\theta w^{\theta-1}\log\ell$ and
$\sum_{\ell\mid N}\log\ell\le\log N=O(w)$. The logarithms
of the bounds sum to $O(1)$. Equation~\eqref{eq:moment} now gives
\[
      \E\big(X_g\mathbf 1_{D_p>aL^c}\big)
           \le (aL^c)^{-\theta}\E(X_gD_p^\theta)
           \ll L^{-c\theta}.
\]
Since $\theta\log L$ is bounded below by a positive constant,
a sufficiently large absolute $c$ proves~\eqref{eq:tail}.
\end{proof}

\section{Conjugates of small relative degree}\label{sec:classes}

To prove~\eqref{eq:class}, we bound the dimension of the span
of the relevant classes and then count orbit points in that span.

\subsection{Height bounds and multiplicative rank}

Let $\hw$ denote the absolute logarithmic Weil height and put
$h=\hw(\alpha)$. For a nonzero polynomial $q$ of leading
coefficient $q_0$ with complex roots $\gamma_i$, write
$\mathcal M(q)=|q_0|\prod_i\max(1,|\gamma_i|)$ for its Mahler
measure. Since $g$ is primitive and irreducible, each of its
roots has height $s^{-1}\log\mathcal M(g)$. In particular
\begin{equation}\label{eq:h}
     0<s h=\log\mathcal M(g)\le\log\mathcal M(f)
          \le\log\norm f_2\le P .
\end{equation}
Here $\norm f_2$ is the Euclidean norm of the coefficient vector.
Kronecker's theorem gives strict positivity since $\alpha$ is
nonzero and not a root of unity. The middle inequalities use
multiplicativity and Jensen's formula, bounding the geometric
mean of $|f|$ on the unit circle by its quadratic mean.

The first height bound controls the factor $a$ in~\eqref{eq:class}.
Apply the relative bound of Amoroso and
Zannier~\cite[Theorem~1.1]{AZ} with base field $\Q$ and abelian
extension $F\cap\Qa$. The degree of $\alpha$ over this extension
is $s/a$. Thus $h\gg ((s/a)\log^{13}(2s))^{-1}$ and~\eqref{eq:h} gives
\begin{equation}\label{eq:a}
                            a\le P L^{O(1)}.
\end{equation}

For the second bound, regard $\Qb^\times/\mu_\infty$ as a
rational vector space in additive notation. Here $\mu_\infty$
is the group of all roots of unity. Rational powers are unique
modulo this group. A set of classes is linearly independent
exactly when the representatives are multiplicatively independent.

Suppose $R<d$, let $k$ attain the minimum in~\eqref{eq:R},
and set
\[
             T=64s/R,\qquad
             S=\{\beta\in\Om:[F(\beta):F]\le T\}.
\]
If $T<1$ then $S$ is empty. Otherwise $\alpha\in S$. We claim
that the classes of $S$ span a space $W$ of dimension at most $k$.

The product estimate needed here goes back to the higher-dimensional
Lehmer problem of Amoroso and David~\cite[Theorem~1.6]{AD}.
We use the explicit bound of Amoroso and
Viada~\cite[Corollary~1.6]{AV}. If $r\le2k$ independent conjugates
generate a field of degree $D$, then
\begin{equation}\label{eq:heights}
        1\le D h^r(10^{50} r^5\log(3D))^{r^2(r+1)^2}
             \le D h^r L^{C_0 k^3 r}
\end{equation}
for an absolute $C_0$, since $D\le d^r$ and $k\le L$.
If $\dim W>k$, we could choose $k+1$ independent classes from
$S$ starting with $[\alpha]\ne0$. Their representatives generate
a field of degree at most $sT^k$, because each further root has
degree at most $T$ over $F$. Consequently
\[
     1\le s h(Th)^k L^{C_0k^3(k+1)}
       \le P\left(\frac{64P}{R}\right)^k L^{C_0k^3(k+1)}<1 .
\]
Indeed $R\ge P^{1+1/k}L^{Ck^3}$ and $C$ is sufficiently large
compared with $C_0$. This proves the claim.

For $k=1$ there are at most two classes in $S$. A rational
multiple of $[\alpha]$ of the same positive height must be
$[\alpha]$ or $-[\alpha]$. In higher dimension we use the
additional fact that all classes belong to one finite orbit.

\subsection{Counting points of an orbit in a subspace}

\begin{lemma}\label{le:orbit}
Let $X$ be an orbit of size at most $d$ under a finite group of
rational linear transformations. Any $r$-dimensional rational
subspace contains at most $(2^r L)^r$ points of $X$.
\end{lemma}

\begin{proof}
Intersect the subspace with the span of $X$, reducing $r$ if
necessary. The case $r=0$ is immediate. We may realize this
span inside $\Q^{|X|}$ with the group permuting coordinates.
Indeed the map sending the standard basis vectors to the orbit
points is equivariant and restricts to an isomorphism on the
orthogonal complement of its kernel. Write vectors in the lifted
subspace as $z=Bu$, taking the columns of $B$ to be a basis for
its integral points. This subgroup of $\Z^{|X|}$ is saturated,
so $B$ has rank $r$ modulo two.

On the orbit each power sum $p_j(u)=\sum_i z_i^j$ is constant.
Put $J=2^rL$. We show that $p_1,\ldots,p_J$ vanish simultaneously
over $\Qb$ only at the origin. The corresponding constant-level equations
then have no solutions at infinity. Their affine zero set is finite,
since the projective closure of a positive-dimensional component
would meet the hyperplane at infinity. B\'ezout's inequality gives
at most $J^r$ points, since all degrees are at most $J$.

Suppose instead that all the power sums vanish at some nonzero
$u$. At a place above two, scale $u$ to be integral with a unit
coordinate. Some $z_i$ is then a unit. Modulo $2$ in the valuation
ring, each $z_i$ is a sum of a subset of the $r$ coordinates of
$u$. Thus there are at most $2^r$ residues, even including zero.
Choose representatives $b$, using zero for the zero residue.
The difference between a unit and a nonunit is a unit. The two
products of $(Z-b)^L$ over the unit and nonunit representatives
are therefore comaximal. The Chinese remainder theorem and monic
division give an integral polynomial $Q$ of degree below $J$
congruent to one modulo the first product and zero modulo the
second.

Now $Q(0)=0$, and $Q(z_i)$ modulo $2^L$ indicates whether $z_i$
is a unit. The vanishing power sums give $\sum_i Q(z_i)=0$.
The number of units is thus divisible by $2^L$, whereas it lies
between $1$ and $d<2^L$. This is a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
The root classes form one rational linear orbit $X$ of size
at most $s$ under $G$. Since $\dim W\le k$, Lemma~\ref{le:orbit}
gives $|X\cap W|\le(2^kL)^k\le L^{O(k^2)}$. By~\eqref{eq:a},
$aL^c|X\cap W|\le PL^{O(k^2)}\le R$ for sufficiently large $C$
in~\eqref{eq:R}. This proves~\eqref{eq:class}, hence
Lemma~\ref{le:target} and Theorem~\ref{th:main}.
\end{proof}

\clearpage
\appendix
\section{A smaller sample size}\label{sec:strong}

Two estimates determine the exponent $Ck^3$ in~\eqref{eq:R}.
The height comparison~\eqref{eq:heights} needs an exponent of
order $k^3$ per independent root. Lemma~\ref{le:orbit} costs an
exponent of order $k^2$ for the number of classes. To reduce the
exponent to order $k$, we improve the height estimate and count
classes jointly with the abelian degree $a$.

\begin{theorem}\label{th:sharp}
Replace $k^3$ by $k$ in~\eqref{eq:R}, with a sufficiently large
absolute $C$. The test still satisfies Theorem~\ref{th:main} and
also has bit complexity
\[
 \soft_A\!\left(dH\exp\!\left(O\!\left(
             \sqrt{\log(2H)\log\log(6d)}\right)\right)\right).
\]
\end{theorem}

The new cap affects only the proof of~\eqref{eq:class}.
We first state the height bound that replaces the application of
Amoroso and Viada~\cite[Corollary~1.6]{AV}.

\begin{theorem}[Product of heights]\label{th:product}
There is an absolute $C_*\ge2$ such that, for all $n\ge1$ and
all multiplicatively independent $x_1,\ldots,x_n$ in a number
field of degree $D$,
\[
   \left(\prod_{i=1}^n\hw(x_i)\right)^{1/n}
         \ge D^{-1/n}(C_* n\log(3D))^{-C_*n}.
\]
\end{theorem}

The dependence on the joint field degree follows the product
bounds of Amoroso and David~\cite[Theorem~1.6]{AD} and Amoroso
and Viada~\cite{AV}. For two numbers, shou~\cite[Theorem~A]{Shou}
gives a more precise logarithmic factor for large $D$.
Here the number of independent conjugates must be allowed to grow.
The exponent on the logarithmic factor for the \emph{product}
is $O(n^2)$ in Theorem~\ref{th:product}, compared with
$n^2(n+1)^2$ in~\eqref{eq:heights}. Appendices~\ref{sec:product}--%
\ref{sec:isolate} give the proof independently of the prime ideal
estimate.

Return to the notation of Section~\ref{sec:classes}, with $R$
and a minimizing $k$ now chosen as in Theorem~\ref{th:sharp}.
For $r\le2k$ independent conjugates generating a field of degree $D$,
Theorem~\ref{th:product} gives
\begin{equation}\label{eq:better}
                          1\le D h^r L^{C_1kr}
\end{equation}
for an absolute $C_1$. Substituting this in the rank argument
gives $\dim W\le k$ when $R<d$ and $T\ge1$. To control $|X\cap W|$
we use several translates of $W$. Each corresponding conjugate of
$F$ contains $F\cap\Qa$, which is normal over $\Q$. Thus a large
$a$ reduces the degree of their compositum.

\subsection{Choosing several conjugates}

\begin{lemma}\label{le:copies}
Let a finite group $G$ act linearly on a rational vector space $V$.
Suppose $X=Gx$ spans $V$, $|X|\le d$, and $x\in W\subseteq V$
for a subspace $W$ with $\dim W\le k\le L$ and $k\ge1$.
If $\dim V\ge4k$, there are $\ell$ translates $\sigma_i W$ with
linearly independent $\sigma_i x$ such that, for
$r=\dim\sum_i\sigma_i W$,
\[
                     k\le r<2k,\qquad
                     |X\cap W|\le L^{O(kr/\ell)}.
\]
\end{lemma}

\begin{proof}
A uniform $\sigma$ has $\Pr(\sigma x\in U)\le\dim U/\dim V$ for any
subspace $U$. Choose a basis of $V$ from $X$ and translate it
by $\sigma$. Each translated basis vector is uniform on $X$,
and at most $\dim U$ of them lie in $U$. Taking expectations
gives the assertion.

To measure how many dimensions a translate can add to a
subspace $D\subseteq V$, write
$e_\sigma(D)=\dim(\sigma W+D)-\dim D$. Put
\[
        b=\min_{\dim U<k}\ \max_{\sigma x\notin U} e_\sigma(U).
\]
Starting at zero, while the sum $U$ has dimension below $k$, adjoin a
translate with $\sigma x\notin U$ adding at least $b$ dimensions.
Each chosen $\sigma_i x$ lies outside the preceding sum, so these
vectors are independent. At termination $k\le r<2k$ and
$1\le b\le r/\ell$. Thus it remains to bound $|X\cap W|$ in
terms of $b$.

We claim there is a $G$-invariant subspace $J$ of dimension at most
$3k$ modulo which $W$ has dimension at most $3b$. Minimize
\[
      \Psi(D)=\E_\sigma\min(e_\sigma(D),4b)+(b/k)\dim D
\]
over rational subspaces. At a minimizing $U$ in the definition
of $b$, the event $\sigma x\in U$ has probability at most $1/4$
and otherwise $e_\sigma(U)\le b$. Hence $\Psi(U)\le b+4b/4+b=3b$.

The function $\Psi$ is submodular,
meaning that its values on two spaces sum to at least its values
on their sum and intersection combined. Indeed $-e_\sigma(D)$ is
$\dim(D\cap\sigma W)-\dim W$, increasing and supermodular.
Taking its maximum with a constant preserves these properties,
by monotonicity if either value is below the constant. Thus sums
of minimizers minimize. There is a unique largest minimizer $J$,
since the values form a finite set and the dimension is bounded.
The invariance of $\Psi$ makes $J$ invariant. Now
$(b/k)\dim J\le3b$ and all $e_\sigma(J)$ are equal. Since their
truncated mean is at most $3b<4b$, each is at most $3b$.

Take a $G$-invariant rational complement of $J$ by averaging.
Each fiber of $X\to V/J$ has size at most the order of the finite
linear group on $J$, which is $\exp(O(k\log(2k)))$ by Minkowski's
bound~\cite[Lecture~I, Theorem~1]{Serre}. Indeed all the
$J$-components belong to one orbit and in each fiber they are
distinct. The stated order bound follows by summing Minkowski's
prime exponents, using $\sum_{p\le u}(\log p)/p=O(\log u)$. On the quotient use Lemma~\ref{le:orbit}
in dimension $q\le\min(k,3b)$. Multiplying the two bounds gives
$|X\cap W|\le L^{O(k+kq)}\le L^{O(kr/\ell)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
It suffices to prove~\eqref{eq:class} when $R<d$ and $T\ge1$.
Let $X$ be the orbit of $[\alpha]$. If its span has dimension
below $4k$, Minkowski's bound directly gives $|X|\le L^{O(k)}$
and~\eqref{eq:a} suffices.

Otherwise apply Lemma~\ref{le:copies} to $x=[\alpha]$ and the
span $W$ of the classes in $S$. Lift the $\sigma_i$ to Galois
elements. Extend the $\ell$ independent classes $[\sigma_i\alpha]$
to $r$ independent classes using roots from the $\sigma_i S$. Their joint field has degree at most
$a(s/a)^\ell T^{r-\ell}$, since the $\ell$ fields
$\sigma_i F$ have degree $s/a$ over their common subfield
$F\cap\Qa$ and each further root has relative degree at most $T$
over one of the $\sigma_i F$. Put $y=64P/R$.
Then \eqref{eq:better}, $sh\le P$ and $Th\le y$ give
\[
  1\le a\left(\frac{P}{ay}\right)^\ell(yL^{C_1k})^r,\qquad
  a\le\frac R{64}\left(a(yL^{C_1k})^r\right)^{1/\ell}.
\]
Since $y\le64P^{-1/k}L^{-Ck}$, $r\ge k$ and $a\le PL^{O(1)}$,
the last parenthesis is at most $L^{-Ckr/2}$ for large enough $C$.
Taking the $\ell$th root saves a factor $L^{Ckr/(2\ell)}$,
which absorbs $L^c |X\cap W|$ by Lemma~\ref{le:copies}.
This proves~\eqref{eq:class} for the smaller cap.

If $P>d$, use $R\le d$. Otherwise substitute
$k=\lceil\sqrt{\log P/\log L}\rceil\le L$. Then
$\log(R/P)\le O(\log L+\sqrt{\log P\log L})$.
Use $P\le2HL$ in~\eqref{eq:cost} to conclude.
\end{proof}

\section{Height from a minimal relation}\label{sec:product}

We prove Theorem~\ref{th:product} independently of the polynomial
input. The degree $D$ gives a dependence among sufficiently many
monomials. Choosing a minimal dependence lets us replace $D$ by
the side length of a box of exponents.

\begin{proposition}\label{pr:box}
Let $z\in(\Qb^\times)^n$ have multiplicatively independent
coordinates. Suppose there is a rational polynomial relation
among the monomials $z^v$, $v\in[0,m]^n\cap\Z^n$, $m\ge1$ integral,
whose support affinely spans $\Q^n$ and has no proper subset
supporting a nonzero rational relation. Then, for an absolute $C$,
\[
         E=m\sum_i\hw(z_i)\ \ge\ (C n\log(3m))^{-Cn}.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:product} from Proposition~\ref{pr:box}]
Set $\tau=(D\prod_i\hw(x_i))^{1/n}$. If $\hw(x_i)>\tau$,
delete that coordinate and recompute $\tau$ with the same $D$.
This only decreases $\tau$ and leaves at least one coordinate.
Write $u$ for the remaining dimension and $\tau$ for its final
value. For $m_i=\lceil\tau/\hw(x_i)\rceil$ we have
\[
          \prod_i(m_i+1)>D,\qquad \prod_i m_i\le2^u D,
          \qquad \sum_i m_i\hw(x_i)\le2u\tau .
\]
The monomials $x^v$ with $0\le v_i\le m_i$ lie in a space of
rational dimension at most $D$, so they are dependent.
Choose a relation of minimal support and one exponent $v_0$ in it.

Let the differences $v-v_0$ have rank $r\ge1$. Choose $r$
of them, $b_1,\ldots,b_r$, and $r$ coordinates giving a minor of
largest absolute value $q>0$. Then $q\le r!\prod m_i$. Cramer's
rule gives $q(v-v_0)=\sum_j e_j b_j$ with integral $|e_j|\le q$.
Choose $w_i$ with $w_i^q=x_i$ and set $z_j=w^{b_j}$, using
multi-index notation for monomials. The independence of the
$b_j$ and the multiplicative independence of the $x_i$ give
multiplicative independence of the $z_j$. We have $z^e=x^{v-v_0}$
exactly, with the same choices of $w_i$ for all exponents. Translating all $e$ by $(q,\ldots,q)$
gives the required minimal support in $[0,2q]^r$ with full affine
span. A relation on fewer terms would pull back to one on a proper
subset of the original support. Each
$\hw(z_j)\le q^{-1}\sum_i m_i\hw(x_i)$, so applying the proposition
with $m=2q$ gives
\[
           (Cr\log(6q))^{-Cr}\le2q\sum_j\hw(z_j)\le4ru\tau .
\]
Since $r\le u\le n$ and
$\log(6q)\ll n\log(2n)+\log(3D)$, enlarging the absolute constant
gives the claimed lower bound for the original $\tau$.
\end{proof}

\paragraph{Proof strategy for Proposition~\ref{pr:box}.}
Let $S$ be the Galois orbit of $z$ over $\Q$ and $S_p$ that of
$z^p$, with powers taken coordinatewise. We follow the use of
auxiliary polynomials and Hilbert functions in the work of
Amoroso and Viada~\cite[Section~3]{AV}. Our intermediate goal
is a simultaneous statement about a whole space of equations.
If $E$ is too small, then at each specified degree scale there
are many primes $p$ for which \emph{every} equation of $S$ at
that scale also vanishes on $S_p$.

Appendix~\ref{sec:move} proves this statement by comparing ranks
and valuations. Appendix~\ref{sec:isolate} uses it twice, with
possibly different primes. Differentiating the equations at the
first scale shows that each point of $S$ is isolated among the
common zeros at a larger scale. Interpolation then produces
equations cutting out exactly $S$. The second application
implies $z^p\in S$, which is impossible by height.

\subsection{Evaluation on a box of monomials}\label{sec:det}

For an integer $t\ge1$ put
\[
       \B_t=\{X^v:v\in[0,tm]^n\cap\Z^n\},\qquad
       N_t=|\B_t|=(1+tm)^n .
\]
A polynomial in the box at $t$ has degree at most $tm$ in
each variable. For a finite set $Y$ in the torus, let $I_t(Y)$
be the kernel of evaluation on $Y$ in the $\Qb$-span of $\B_t$,
and $h_t(Y)$ the rank of this evaluation. Let $H_t(Y,b)$ be
the rank when we evaluate all Hasse derivatives of total order below
$b$. The derivative indexed by $a$ at $y$ is the coefficient of
$U^a$ in $F(y+U)$. Thus $H_t(Y,1)=h_t(Y)$.

For a Galois orbit $Y$ of $y$, the evaluation kernels are defined
over $\Q$, and a rational polynomial nonzero somewhere on $Y$
is nonzero everywhere on $Y$. Write $E_Y=m\sum_i\hw(y_i)$.

We will repeatedly use
\begin{equation}\label{eq:growth}
 h_t(Y)\le(t/u)^n h_u(Y)\ (t\ge u\ge1),\qquad
 H_t(Y,b)\le\binom{n+b-1}n h_t(Y).
\end{equation}
For the first bound enlarge one side at a time. Its restriction
spaces are $V+TV+\cdots+T^jV$, where $T$ multiplies by one
coordinate. The successive dimension increments are nonincreasing
since $T$ maps each new quotient onto the next. This gives ratio
at most $(tm+1)/(um+1)$ per side. For the second bound multiply a
derivative row of index $a$ by $y^a$ at the evaluation point.
For a fixed $a$ the resulting matrix is the evaluation matrix with
each column $v$ multiplied by $\binom va$, so each index adds rank at most $h_t(Y)$.

\subsection{Determinants and small integral equations}

Throughout the estimates below $Y$ is a single Galois orbit.
Work in a number field $K$ containing all coordinates. At $v\mid p$
use $v(p)=1$, $|a|_v=p^{-v(a)}$ and $w_v=[K_v:\Q_p]/[K:\Q]$.
With the usual absolute values and local degree weights at infinity,
$\hw(a)=\sum_v w_v\log\max(1,|a|_v)$. Homogenize each variable
separately to degree $tm$. Scale each pair representing $y_i$ to
have maximum absolute value one. At a finite place write
$v_t^*(F(y))$ for the valuation after this normalization. Thus
\[
       v_t^*(F(y))=v(F(y))+tm\sum_i\max(0,-v(y_i)).
\]
In particular, increasing $t$ can only increase this valuation.

\paragraph{Determinant bound.}
Take the free abelian group on $\B_t$ modulo the integral
polynomials vanishing to order at least $b$ at every point
of $Y$. The relations are saturated, so the quotient is free
of rank $r=H_t(Y,b)$. Let $C$ be its quotient matrix in an integral basis.
Each maximal minor has log absolute value at most $rA$ with
\begin{equation}\label{eq:minor}
           A=\tfrac12\log r+(b-1)\log N_t+tE_Y .
\end{equation}
Indeed take $r$ independent rows of the scaled evaluation matrix
above. Their maximal minors are proportional to those of $C$,
which are relatively prime by surjectivity. Their projective
height thus equals the logarithm of the largest absolute minor of
$C$. At finite places the normalized entries are integral.
At infinity the binomial coefficients are bounded by $N_t^{b-1}$.
Hadamard's inequality gives the first two terms, and the height
cost of normalizing the coordinates is $tE_Y$ per row.

For $b=1$ fix these rows and let $\Delta_v$ be the determinant
of evaluation on an integral basis with the above normalization.
Then
\begin{equation}\label{eq:det}
   \sum_p\log p\sum_{v\mid p}w_v\,v(\Delta_v)
                   \le r(\tfrac12\log r+tE_Y).
\end{equation}
In fact any independent $r$ monomial columns give that determinant
times a nonzero integer. Apply the product formula to their determinant
before normalization and use the same archimedean bound.
Basis changes invertible over $\Z_{(p)}$ preserve the valuation.

\paragraph{Many small relations.}
For integral $Q\ge2$, the integral relations in this derivative
kernel with coefficient sup norm at most $Q$ span a space of
codimension at most
\begin{equation}\label{eq:short}
           r\,(A+\log(4N_t))/\log Q
              \qquad\text{inside the kernel}.
\end{equation}
Use as a frame the $r$ columns of $C$ of largest absolute determinant
$M$. All columns have coordinates of absolute value at most one in
this frame. The image of $\{0,\ldots,Q-1\}^{N_t}$ lies in a box
of radius $N_t Q$ in at most $M$ cosets of $\Z^r$.
There are at most $M(4N_t Q)^r$ images. A largest fiber lies in an
affine space of dimension at least
$N_t-r-r(A+\log(4N_t))/\log Q$, since projection onto a suitable
set of $j$ coordinates is injective on a $j$-plane. Use differences
within that fiber and $M\le\exp(rA)$.

\paragraph{Amplifying a valuation.}
Let $F$ be integral, in the box at $d$, and nowhere zero on $Y$.
Write $\norm F_1$ for the sum of the absolute coefficients. Put $u=4nbd$, $k=u+bd$ and $r=h_k(Y)$.
Outside primes of total log weight at most
\begin{equation}\label{eq:except}
          4(\tfrac12\log r+kE_Y+b\log\norm F_1),
\end{equation}
the columns $F^b\B_u$ have rank at least $r/2$ modulo $p$ in
the integral quotient for simple evaluations at $k$. The excluded
primes can be chosen using just $I_k(Y)$, $F$ and the parameters.
Indeed multiplication by $F^b$ is injective on restrictions.
By~\eqref{eq:growth} the restriction rank of these columns is
$h_u(Y)\ge(1+1/(4n))^{-n}r>3r/4$. Choose an independent set
of this size and complete it by monomial columns. Their nonzero integer
determinant has log size bounded by $r$ times the parenthesis in
\eqref{eq:except}, by multilinearity and \eqref{eq:minor} for
simple evaluations. A rank loss of $r/4$ forces at least that
valuation of the determinant.

Consequently if $v_d^*(F(y'))\ge c_p\ge0$ at all $y'\in Y$
and all $v\mid p$ for primes outside this exceptional set, then
\begin{equation}\label{eq:amplify}
             \tfrac b2\sum_p c_p\log p
                        \le\tfrac12\log r+kE_Y .
\end{equation}
At each such prime complete independent product columns to a
basis over $\Z_{(p)}$. Each of the at least $r/2$ product columns
contributes at least $bc_p$ to the valuation of the normalized
determinant. Apply \eqref{eq:det} on the fixed rows, with $c_p=0$
at excluded primes. The inequality also applies to a single
nonexceptional prime.

\section{Equations at a point and its powers}\label{sec:move}

We want to deduce $I_t(S)\subseteq I_t(S_p)$ for many primes
simultaneously for all equations at a fixed $t$. The first
step compares vanishing at $z$ with divisibility at $z^p$.
We also need the reverse implication to prevent the rank of
evaluation from dropping at too many primes.

\subsection{Two local estimates}

For an integral polynomial $F$ in the box at $t$, let
$\ord_z F$ denote its order of vanishing in characteristic zero.
At every place $v$ above $p$, including ramified places, we have
\begin{align}
 \ord_z F\ge b &\ \Longrightarrow\ v_t^*(F(z^p))\ge b,
       \label{eq:forloc}\\
 \ord_{z^p}F\ge b &\ \Longrightarrow\ v_t^*(F(z))\ge b/p.
       \label{eq:backloc}
\end{align}
The forward estimate~\eqref{eq:forloc} is a version of the
Frobenius argument of Dobrowolski~\cite[Lemma~2]{Dob} in several
variables. See Amoroso and David~\cite[Theorem~3.1]{AD} for the
total-degree estimate and Amoroso and Viada~\cite[proof of
Proposition~3.1]{AV} for its use in extrapolation. We give a
common proof of the two estimates with separate degrees.

\begin{proof}[Proof of~\eqref{eq:forloc} and~\eqref{eq:backloc}]
Use normalized pairs $x$ over a finite extension of $\Q_p$
and their $p$th powers at $z^p$. Homogenization preserves the
required vanishing orders since denominators are nonzero.
Let $\pi$ be a uniformizer with Eisenstein polynomial $G$ over
the maximal unramified subfield. Write the entries of $x$ as
$f_i(\pi)$ with integral coefficients in that subfield. Such
expansions exist since the valuations of the terms in the power
basis have distinct fractional parts. Let $\sigma$ be the Frobenius
of the unramified subfield.

For \eqref{eq:forloc} substitute $f_i(U)$ in each Hasse derivative
of multi-index $a$ with $|a|<b$. The result is divisible by
$G(U)^{b-|a|}$ since it vanishes to order at least $b-|a|$
at every conjugate of $\pi$ over the unramified subfield. The
quotient is integral by monic division. Apply $\sigma$ to coefficients and set
$U=\pi^p$. Then $G^\sigma(\pi^p)\equiv0\bmod p$ and
$f_i^\sigma(\pi^p)\equiv x_i^p\bmod p$.
Taylor expansion at these approximations gives valuation at least
$(b-|a|)+|a|=b$ in every low-order term.

For \eqref{eq:backloc} substitute $f_i(U)^p$ instead, apply
$\sigma^{-1}$ and set $U=\pi^{1/p}$. Now
$(G^{\sigma^{-1}}(U))^p\equiv0\bmod p$ and
$(f_i^{\sigma^{-1}}(U))^p\equiv x_i\bmod p$.
The same argument gives $(b-|a|)/p+|a|\ge b/p$.
Higher terms in both expansions have valuation at least $b$.
\end{proof}

\subsection{A common set of primes for all the equations}

Put $B=\lceil(C_2 n\log(3m))^{C_2 n}\rceil$ for a sufficiently
large absolute $C_2$. Suppose for contradiction that $E\le B^{-1000}$.
For primes $B^{50}\le p\le B^{100}$ give each weight $(\log p)/p$.
Their total weight is at least $40\log B$ by the prime number
theorem. Set $W=\lceil\log N_{B^{600}}\rceil$ and $b=20W$.
These choices give the inequalities
\[
 n,\ W,\ b,\ 2^n,\ (1+b)^n\le B^{1/100},
 \qquad \log N_t\le W,\quad ptE\le1\quad(t\le B^{600}).
\]
Indeed $W\le 2+n(\log(2m)+600\log B)$. It is at most
$(C_2 n\log(3m))^4$ for $C_2$ large, so $(1+b)^n\le B^{1/100}$. All ranks below are over characteristic zero unless reduction
is indicated. We distinguish the weight $\sum_p(\log p)/p$ of
a set of primes in this interval from its sum $\sum_p\log p$
in~\eqref{eq:except}.

\begin{lemma}\label{le:transport}
For each integer $1\le t\le B^{300}$ the inclusion
\begin{equation}\label{eq:for}
                   I_t(S)\subseteq I_t(S_p)
\end{equation}
holds on a set of primes of weight at least $30\log B$.

Also, an integral polynomial $F$ in the box at $B^{300}$ with
$\log\norm F_1\le B^5$ vanishes on $S$ if
$v_{B^{300}}^*(F(z'))\ge1/p$ at every $z'\in S$ and every $v\mid p$
on primes of weight at least $10\log B$.
\end{lemma}
\begin{proof}
The second assertion follows from~\eqref{eq:except} and
\eqref{eq:amplify} with $Y=S$ and $d=B^{300}$. If $F$ were
nonzero on $S$, the exceptional weight would be
$O((W+b B^5)/B^{50})<1$, whereas \eqref{eq:amplify} bounds
the remaining weight by $2(W+1)/b<1$.

To prove~\eqref{eq:for}, we first show that most of the $S_p$
have large evaluation rank. We then bound the number of distinct
equation spaces among them. For each space violating the inclusion,
a single small polynomial will witness the violation for the
entire group of primes with that space.

\paragraph{Step 1. Most ranks stay large.}
Write $h_t=h_t(S)$. At each fixed scale $t\le B^{500}$ call
$p$ good at $t$ if $H_t(S_p,b)\ge h_t/2$. Other primes have
weight below one. Indeed take $h_t$ independent monomial columns
and as many rows with nonzero determinant on $S$. For every bad
prime, a unimodular change of these columns gives at least $h_t/2$
integral equations vanishing to order $b$ on $S_p$, by saturation
of the derivative kernel on these columns. Each of these columns
contributes at least $b/p$ to the normalized determinant valuation
by~\eqref{eq:backloc}. The change of basis may depend on $p$,
but it preserves the determinant up to sign. Applying the product
formula as in~\eqref{eq:det} gives a total weight at most
$2(W+1)/b$ for these primes.
For good primes \eqref{eq:growth} gives
\[
                    h_t(S_p)\ge B^{-1/50}h_t .
\]

\paragraph{Step 2. There are few possible equation spaces.}
Fix $k\le B^{400}$ and put $\nu=Bk$. Among the primes good at
$\nu$ there are fewer than $B$ distinct spaces $I_k(S_p)$.
Otherwise choose $B$ such spaces in order of nonincreasing
dimension. For each target space take from each earlier space a
rational form outside the target. Their product vanishes on the
earlier orbits and nowhere on the target. This product is in the
box at $\nu=Bk$ because there are fewer than $B$ factors.
Multiply by $h_\nu(S_p)$ monomials in the box at $\nu$ whose
restrictions to the target $S_p$ are independent. Evaluation
on the $B$ orbits gives a block triangular matrix with full
column rank on each diagonal block. Thus their union $Y$ has
\[
             h_{2\nu}(Y)\ge B^{1-1/50}h_\nu .
\]
But $H_{2\nu}(S,b)\le B^{2/100}h_\nu$ by \eqref{eq:growth}.
Apply \eqref{eq:short} to this derivative kernel with
$Q=\lceil e^W\rceil$. Since $A\le(b+1)W+1$, the small integral
forms span a subspace of codimension at most $B^{1/10}h_\nu$
in the whole box. Thus some such $F$ is nonzero on a target
$S_p$. For this $F$, $\ord_z F\ge b$ and $F(z^p)\ne0$.
By~\eqref{eq:forloc} and the product formula for this value,
\[
                    b\log p\le\log\norm F_1+2\nu p E\le3W+1 ,
\]
which is impossible.

\paragraph{Step 3. Bounding the primes where inclusion fails.}
Take $d=2t$ and $k=(4n+1)bd$ as in \eqref{eq:except}. Keep
primes good at $t$ and $Bk$, losing weight at most two.
Here $k\le B^{400}$ and $Bk\le B^{500}$. Group the primes
by $I_k(S_p)$, which also determines every smaller equation space
by restriction. Step 2 gives fewer than $B$ groups.

If \eqref{eq:for} fails in one group, choose a rational witness
and multiply by $h_t(S_p)$ monomials from the box at $t$ independent
on one representative orbit $S_p$. These give that many independent
restrictions from $I_{2t}(S)$. By \eqref{eq:short} with $b=1$
there and $Q=\lceil e^B\rceil$, the small relations have codimension
inside $I_{2t}(S)$ at most
\begin{equation}\label{eq:codim}
        (4W+2)h_{2t}/B < B^{-1/50}h_t\le h_t(S_p).
\end{equation}
Thus an integral $F\in I_{2t}(S)$ with $\log\norm F_1\le2B$
is nonzero on the representative orbit. The common space
$I_k(S_p)$ makes this same $F$ nonzero on every orbit in the group.

Apply \eqref{eq:except} with the original $b$ to this one $F$
and the common quotient at $k$. The excluded primes in the group
have $\sum_p\log p\le B^2$, since the quotient and $F$ are fixed
and $kE_{S_p}=kpE\le1$ throughout the group. For every other prime of the
group use \eqref{eq:forloc} with order one and apply
\eqref{eq:amplify} just at that prime on its own orbit $S_p$.
This would give $b\log p/2\le W+1$. Hence all failing groups
together cost weight at most $B^3/B^{50}$. The remaining
weight is at least $40\log B-2-B^3/B^{50}\ge30\log B$.
\end{proof}

\section{Isolating the orbit}\label{sec:isolate}

We finish Proposition~\ref{pr:box} under the contradiction
hypothesis $E\le B^{-1000}$. If a curve passed through $z$ in
the common zero set, orders of its coordinate functions would
give a nonzero integer vector. We will use the two conclusions of
Lemma~\ref{le:transport} to show that this vector annihilates
all the logarithmic gradients at the original scale. Minimality
rules this out.

\subsection{Logarithmic derivatives}

For a polynomial $F$ put
$\theta_i=X_i\partial_{X_i}$ and
$\nabla_* F=(\theta_1 F,\ldots,\theta_n F)$.
Write $V_t$ for the span over $\Qb$ of $\nabla_* F(z)$ for
$F\in I_t(S)$. By minimal support and full affine span,
\begin{equation}\label{eq:rational}
   V_1^\perp\cap\Z^n=\{0\},
\end{equation}
where the perpendicular uses the ordinary bilinear pairing.
Indeed if $u$ belongs to this intersection, the given minimal
relation $\sum_v c_v z^v=0$ also satisfies
$\sum_v (u\cdot v)c_v z^v=0$. Subtract a multiple of the first
relation canceling one term. Minimality makes all $u\cdot v$ equal,
whence $u=0$.

\paragraph{Small equations give the required gradients.}
For $t\le B^{200}$ the gradients at $z$ of integral
$A\in I_{2t}(S)$ with $\log\norm A_1\le2B$ span a space
containing $V_t$. Indeed the small relations have codimension
less than $h_t(S)$ inside $I_{2t}(S)$ by the first inequality
of~\eqref{eq:codim}, which only uses~\eqref{eq:growth}
and~\eqref{eq:short}. If a gradient were missing, one could
choose $F\in I_t(S)$ with rational coefficients witnessing this,
since the kernel has a rational basis. Its gradient would be
missing also at every conjugate point. The products of $F$ with
$h_t(S)$ monomials independent on $S$ would be independent modulo
the small relations. To see this, differentiate a putative linear
combination at each conjugate. The coefficient polynomial multiplying
$F$ must vanish on $S$, so all coefficients are zero.

\paragraph{A stable range.}
Starting at $2B^{100}$, multiply $t$ by $10n^2$ at each step.
The spaces $V_t$ are nested of dimension at most $n$, so among
the first $n+1$ steps there is one with
$V_t=V_{10n^2t}$. Even the largest endpoint is below $B^{110}$
by the choice of $C_2$.
Choose integral $A_j\in I_{2t}(S)$ with $\log\norm{A_j}_1\le2B$
whose gradients at $z$ form a basis for this space.
Take a nonsingular pivot minor $J(z)$ of their gradient matrix.
For each free column form a polynomial null vector $v_l(X)$
with entry $J(X)$ in that position, zero in the other free
positions and pivot entries given by the signed minors in
Cramer's rule. With no rows use the standard basis.

Write $D_l=v_l\cdot\theta$. These derivations annihilate each
$A_j$ identically. Moreover for any rational relation in the box
at $10n^2t$ they give zero at $z$, hence at all conjugates.
The entries of $v_l$ are in the box at $a=2nt$.
Thus applying at most $n$ of the $D_l$ in any order to a rational
relation in the box at $2B^{100}$ still gives a relation on $S$.
Indeed each derivation increases the box parameter by at most $a$,
and $2B^{100}+na\le10n^2t$.

\subsection{A curve would give an integer direction}

Let $\lambda=B^{200}$ and $X_\lambda$ be the common zero set
of $I_\lambda(S)$ in the torus. Form a matrix $U$ with polynomial
columns
\[
      U_{l_1,\ldots,l_j}
       =D_{l_1}\cdots D_{l_{j-1}}v_{l_j},
                         \qquad 1\le j\le n .
\]
Every column is in the box at $na$. Every minor is integral,
is in the box at $n^2a<\lambda$, and has log one-norm at most
$B^3$ if nonzero. Indeed a logarithmic derivative costs at most
$W$ in log one-norm, a $v_l$ entry at most
$n(2B+W)+\log(n!)$, and a further $D_l$ adds at most this
plus $W+\log n$. Use the determinant expansion and
$n,W\le B^{1/100}$.

\begin{lemma}\label{le:direction}
If $z$ is not isolated in $X_\lambda$, then the column space
of $U(z)$ contains a nonzero $u\in\Z^n$ with
$\log\norm u_\infty\le W$.
\end{lemma}
\begin{proof}
Take an irreducible curve through $z$ in $X_\lambda$, of degree
at most $(n\lambda m)^n$. Such a curve is obtained by cutting
a positive-dimensional component through $z$ by general hyperplanes
through $z$. The component bound is B\'ezout's inequality since
the equations have ordinary degree at most $n\lambda m$.
On the curve's function field over $\Qb$ take a nonzero derivation
$\delta$ and let $w=(\delta X_i/X_i)_i$. We use the coordinate
functions on the curve. They generate its function field, so
$w\ne0$. The pivot is nonzero generically and the $A_j$ vanish
on the curve, so $w$ is a linear combination of the $v_l$ there.
By the chain rule, differentiating any restricted polynomial
amounts to that same combination of the $D_l$. Thus
$w,\delta w,\ldots,\delta^{n-1}w$ belong to the column space of
$U$ over the function field, by the product rule.

The span of this list is stable under $\delta$. Either it has
full dimension or the first dependence already makes the preceding
span stable. It therefore has a constant basis. Indeed put a basis
matrix in a form with an identity pivot block. Its derivative lies
in the span with zero pivot entries, so is zero. The constants
are $\Qb$ since the function field has transcendence degree one
in characteristic zero.

At a point of the smooth projective model where some coordinate has
a zero or pole, put $u=(\ord X_i)_i$. This nonzero integral vector
belongs to the same constant space. Every constant row annihilating
$w$ gives a vanishing linear combination of $\mathrm dX_i/X_i$,
so it annihilates their residues $u_i$. Each $|u_i|$ is at most
the curve degree by the two hyperplane sections defining $X_i$.
Its logarithm when nonzero is at most $W$.

Finally the rank of $U$ on the curve equals its rank at $z$.
Indeed if a minor vanished at $z$, its rational coefficients
would make it vanish on $S$. Since it lies in the box at
$\lambda$, it would vanish on all of $X_\lambda$ and therefore
on the curve. Adjoining $u$ does not increase the
generic rank, so it does not increase the rank at $z$ either.
\end{proof}

\subsection{Eliminating the direction}

Suppose $z$ is not isolated and choose $u$ as in
Lemma~\ref{le:direction}. Take an integral $A\in I_2(S)$
with $\log\norm A_1\le2B$. At the primes in \eqref{eq:for}
for $t=2$, $A(X^p)$ vanishes on $S$. It lies in the box at
$2B^{100}$. For every word of length $1\le j\le n$ we have
\[
 D_{l_1}\cdots D_{l_j} A(X^p)
   =p\,\nabla_* A(X^p)\, U_{l_1,\ldots,l_j}(X)+p^2 F(X)
\]
with integral $F$ in the box at $2p+ja$. The first derivative
introduces a factor $p$. Every subsequent derivative falling on the
pulled-back gradient introduces another. The left side vanishes
at all points of $S$ by the stable range. Divide by $p$ before
reduction. This gives
\begin{equation}\label{eq:local}
                    \nabla_* A(z^p)\,U(z)\equiv0\bmod p
\end{equation}
at every place above $p$ and every conjugate, in the normalized
coordinates used below.
For nonintegral coordinates, homogenize the identity in the box
at $2p+na$, lifting the gradient in the box at $2$ before the
power substitution and all columns in the box at $na$. The
congruence then holds on normalized pairs.

Choose a maximal rank minor $J_0$ of $U$ nonzero at $z$.
By Cramer's rule $J_0(z)u$ is a combination of columns with
coefficients given by minors replacing one column by $u$.
If its order is $r$, use boxes at $rna$ and $(r-1)na$ for the
two types of minors so this equality also holds on normalized
pairs. By \eqref{eq:local}, $J_0(z)\nabla_* A(z^p)u\equiv0\bmod p$.
Multiply by $J_0(z)^{p-1}$ and use Frobenius on the coefficients
to get
\[
                  (J_0(z)\nabla_* A(z)u)^p\equiv0\bmod p .
\]
No minor has been inverted modulo $p$. The fixed polynomial
$J_0\nabla_* A\,u$ has size at most $B^{300}$ in the box and log
one-norm at most $B^5$ if nonzero. Its normalized valuation is at
least $1/p$ on primes of weight at least $30\log B$.
Lemma~\ref{le:transport} gives its exact vanishing at $z$.
Here we may use the same $J_0$ at every conjugate because
its coefficients and $u$ are rational. Since $J_0(z)\ne0$,
we have $\nabla_* A(z)u=0$ for every such $A$. The small-gradient assertion at $t=1$ contradicts
\eqref{eq:rational}. This proves isolation.

\subsection{From isolation to interpolation}

\begin{proof}[Completion of the proof of Proposition~\ref{pr:box}]
Every point of $S$ is now isolated in $X_\lambda$ by conjugacy.
Homogenize the equations in ordinary total degree
$d_0=n\lambda m$. We apply the interpolation bound of Chardin
and Philippon~\cite[Corollary~3]{CP}, with their
erratum~\cite{CPE}, in the form stated by Amoroso and
Viada~\cite[Theorem~3.4]{AV09}.

Let $I$ be the homogeneous ideal generated by these forms and
$J$ the radical ideal of the projective point set $S$. Each
point is isolated in the torus, an open subset of projective
space. Hence $J$ has codimension $n$ and contains the intersection
of all codimension-$n$ primary components of $I$. The cited bound
at degree $\nu=nd_0+1>nd_0-n$ gives Hilbert function at least
$\deg J=|S|$ for the quotient by $J$. This Hilbert function is
the rank of evaluation at $S$, so we can interpolate all functions
on $S$ in degree at most $\nu$. Other components of the zero
set of $I$ cause no difficulty.

Let $Q_y$ interpolate the point indicators for $y\in S$.
The equations $\sum_y Q_y=1$ and
$Q_y(X)(X_i-y_i)=0$ cut out exactly $S$. Their degrees fit the
box at $B^{300}$, since $nd_0+2\le B^{300}m$.
By \eqref{eq:for} at this scale, $z^p$ lies in $S$ for some prime
$p$. This contradicts $\hw(z_1^p)=p\hw(z_1)>\hw(z_1)$.
Thus $E>B^{-1000}$. By the choice of $B$ this proves
Proposition~\ref{pr:box} after enlarging the absolute constant,
and completes the proof of Theorem~\ref{th:product}.
\end{proof}

\end{document}